\documentclass[11pt,a4paper]{article}
\usepackage[margin=31mm,top=27mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,fancyhdr}
\definecolor{ink}{HTML}{15334E}
\definecolor{teal}{HTML}{00665E}
\usepackage[colorlinks=true,urlcolor=teal,citecolor=teal,linkcolor=teal,pdfauthor={Daniel Cahill},pdftitle={Continuity of the density fingerprint under affine dissimilarity}]{hyperref}
\newcommand{\R}{\mathbb R}
\newcommand{\da}{d_{\mathrm{AT}}}
\newcommand{\db}{d_{\mathrm B}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\heading}[1]{\par\medskip{\large\bfseries\color{ink}#1}\par}
\newcommand{\lead}[1]{{\bfseries\color{teal}#1}\enspace}
\newcommand{\mean}[2]{\langle #1\rangle_{#2}}
\begin{document}
{\color{ink}\LARGE\bfseries Continuity of the density fingerprint\\[3pt] under affine dissimilarity\par}
\medskip
{\large Daniel Cahill}\par
\medskip
\lead{Abstract}The density fingerprint of a periodic point set in Euclidean three-space is continuous for the affine dissimilarity proposed by Edelsbrunner, Heiss, Kurlin, Smith and Wintraecken. We couple the two cell averages by adding independent random translations. An annulus estimate then controls bounded radii, while a finite set of sites and the damping of high orders give uniform control over the full fingerprint.

\heading{1\quad The question and the result}
Write $A=M+\Lambda\subset\R^3$ for a nonempty periodic set with a full-rank lattice and a finite motif of distinct representatives in a half-open cell $U_A$. For $r\ge0$ let $N_A(x,r)$ count sites of $A$ in the closed ball of radius $r$ about $x$. For $k=0,1,\ldots$ set
\[
  \psi_k^A(r)=\mean{\one_{\{N_A(\cdot,r)=k\}}}{A},
  \qquad \mean{f}{A}=\frac{1}{\vol U_A}\int_{U_A}f(x)\,dx .
\]
Thus $\Psi(A)=(\psi_k^A)_{k\ge0}$ is the fingerprint in \cite[Definition 3.1]{socg}. With $Q$ another such set, the distances of \cite[eqs.~(5)--(6)]{socg} are
\[
 \db(A,Q)=\inf_{\gamma:A\simeq Q}\sup_{a\in A}\|a-\gamma(a)\|,\qquad
 d_\infty(\Psi(A),\Psi(Q))=\sup_{k\ge0,\ r\ge0}
       \frac{|\psi_k^A(r)-\psi_k^Q(r)|}{(k+1)^{2/3}} .
\]
The first infimum ranges over bijections and may be infinite. For invertible affine $\tau x=Tx+b$ with singular values $s_1\ge s_2\ge s_3>0$ of $T$, put
\[
 \da(A,Q)=\inf_\tau\max\left\{
    \min\{\db(A,\tau Q),\db(\tau A,Q)\},
     |\log s_1|,|\log s_3|\right\}.
\]
\lead{Theorem}For every such $A$ and every $\varepsilon>0$ there is a $\delta>0$ such that every such $Q$ with $\da(A,Q)<\delta$ satisfies
$d_\infty(\Psi(A),\Psi(Q))<\varepsilon$.

This answers the question following equation (16) of \cite{socg}, repeated in \cite[\S5.6, eq.~(5.14)]{thesis}. The ordinary bottleneck continuity theorem in \cite{socg} motivates the shell comparison. Here both the distortion of radii and the possible absence of a common period lattice matter.

\newpage
\heading{2\quad A coupling of the two cell averages}
Fix $0<t\le1$ and assume $\da(A,Q)<\log(1+t)$. Choose an affine map making the defining maximum strictly smaller than this threshold. Its linear part and inverse both have operator norm at most $1+t$. One of the two matchings can be chosen with displacement less than $\log(1+t)\le t$. In the second branch use this affine map, and in the first branch use its inverse. Relabelling the resulting map as $F(x)=Tx+b$, we get a bijection $\gamma:A\to Q$ such that, for $p=\|x-a\|$ and $q=\|F(x)-\gamma(a)\|$,
\begin{equation}
 q\le (1+t)p+2t,\qquad p\le(1+t)q+2t . \label{matching}
\end{equation}
Indeed, in the forward branch the first error is at most $t$ and applying the inverse enlarges it to at most $(1+t)t$. In the reverse branch the roles interchange. Neither infimum needs to be attained.

\lead{Averaging lemma}Let $X,Y$ be independent uniform points of $U_A,U_Q$, respectively, and put $Z=X+T^{-1}Y$. For any nonnegative measurable functions $f,g$ periodic under the respective lattices,
\[
 \mathbb E f(Z)=\mean{f}{A},\qquad \mathbb E g(F(Z))=\mean{g}{Q}.
\]
For the first equality condition on $Y$. Translation of a fundamental cell leaves the integral of a periodic function unchanged. For the second, condition on $X$ and use $F(Z)=TX+b+Y$. Tonelli's theorem justifies both orders of integration. In particular, a pointwise inequality between $f(x)$ and $g(F(x))$ transfers to their separate cell averages.

\lead{Counting a shell}For a measurable $S\subset\R^3$ let
$G_S(x)=\sum_{a\in A}\one_S(x-a)$. This function is periodic and
\[
 \mean{G_S}{A}=\frac{|M|}{\vol U_A}\vol S.
\]
Indeed, for each motif point $m$, integrating the summands over $U_A$ and translating gives the integral of $\one_S$ over the cells $U_A-m-\lambda$ for $\lambda\in\Lambda$. They partition space up to null sets.

Suppose that, for all $x,a$, the tests $p\le r$ and $q\le r$ agree whenever $x-a\notin S$. The two exact-count indicators at $x,F(x)$ can differ only if $G_S(x)\ge1$. Apply the lemma to both inequalities obtained by adding $G_S$ to either indicator. For the closed shell $\ell\le\|z\|\le u$, with $0\le\ell\le u$, this yields
\begin{equation}
 |\psi_k^A(r)-\psi_k^Q(r)|\le D_A(u^3-\ell^3),\qquad
 D_A=\frac{|M|\vol B(0,1)}{\vol U_A}.\label{shell}
\end{equation}
The shell is a closed ball minus an open ball. This includes $\ell=0$ and zero-width shells.

\newpage
\heading{3\quad Uniform control and conclusion}
Choose $K$ so that $(k+1)^{-2/3}\le\varepsilon/2$ for all $k\ge K$. Such orders already satisfy the required bound because probabilities lie in $[0,1]$.

\lead{Large radii}Choose $K+1$ distinct sites of $A$. Take $R>0$ larger than the sum of an upper bound for the norms in $U_A$ and the largest norm among those sites, with one unit of slack. Every ball of radius $R$ contains at least $K+1$ sites by translating its centre into $U_A$. For cells that tile only almost everywhere, a point within distance one of the centre can be translated into $U_A$, which explains the slack. By \eqref{matching}, every ball about $F(x)$ of radius $L=2R+2$ contains at least as many sites of $Q$. Surjectivity of $F$ now shows that both exact-count probabilities vanish for $k\le K$ and $r\ge L$.

\lead{Bounded radii}For $0\le r\le L$ put $w=t(L+2)$, $\ell=\max(0,r-w)$ and $u=r+w$. If $p<\ell$, then $q\le p+tp+2t<r$. If $q\le r$, then $p\le r+tr+2t\le u$. Thus disagreement is confined to the shell in \eqref{shell}. Since $u-\ell\le2w$ and $u\le2L+2$,
\[
 |\psi_k^A(r)-\psi_k^Q(r)|\le 6D_A(L+2)(2L+2)^2t=:C_A(L)t .
\]
Take $t=\min\{1,\varepsilon/(2(C_A(L)+1))\}$ and $\delta=\log(1+t)>0$.
Every weighted difference is at most $\varepsilon/2$, and the same holds for the supremum. This proves the theorem.\hfill$\square$

\heading{Formal scope}
The Lean 4 theorem \texttt{Fingerprint.density\_fingerprint\_continuous} uses arbitrary real bases of Euclidean three-space and finite nonempty motifs embedded in their half-open cells. Sites indexed by $(m,\lambda)$ are $m-\lambda$, a bijective enumeration. The operator norms of $T$ and $T^{-1}$ are $s_1$ and $1/s_3$, so their absolute logarithms give the two penalties in the question. The proof establishes continuity. It makes no claim of an optimal rate or an inverse theorem.

Daniel Cahill directed the research. AI assisted the mathematics, formalization and writing. Local proof checking does not establish historical priority or independent peer review.

\par\medskip\noindent\textbf{AI tools.} OpenAI GPT-6.2 Astra and GPT-6.3 Astra were used in research, proof development, formalization, verification and manuscript writing. The accompanying Lean verification covers the precise formal statements documented in the proof project; independent human peer review is not claimed.
\end{document}